\documentclass[11pt]{amsart}

\usepackage{upquote}
\usepackage{amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage{multicol}
\usepackage{longtable}
\usepackage{array}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Lam}{\Lambda}
\newcommand{\Tr}[1]{T(#1)}
\newcommand{\bd}{\operatorname{bd}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\knaster}{%
\foreach \r in {0.5,0.48765,0.47531,0.46296,0.42593,0.41358,0.40123,0.38889,0.27778,0.26543,0.25309,0.24074,0.2037,0.19136,0.17901,0.16667}
  {\draw ({0.5+\r},0) arc[start angle=0,end angle=180,radius=\r];}
\foreach \r in {0.16667,0.15432,0.14198,0.12963,0.09259,0.08025,0.0679,0.05556}
  {\draw ({0.83333-\r},0) arc[start angle=180,end angle=360,radius=\r];}
\foreach \r in {0.05556,0.04321,0.03086,0.01852}
  {\draw ({0.27778-\r},0) arc[start angle=180,end angle=360,radius=\r];}
\foreach \r in {0.01852,0.00617}
  {\draw ({0.09259-\r},0) arc[start angle=180,end angle=360,radius=\r];}
\draw ({0.03086-0.00617},0) arc[start angle=180,end angle=360,radius=0.00617];}

\begin{document}

\title[Finite cardinalities of $\D(X)$]{All finite cardinalities of the hyperspace of regular subcontinua}

\author{Lucas Alves de Almeida}
\address{Independent researcher}
\email{lucasderiva8x@gmail.com}



\begin{abstract}
For a metric continuum $X$, let $\D(X)$ be the family of subcontinua $A$ of $X$ with $A=\cl_X\intr_XA$. Ordo\~nez asked which finite numbers occur as $|\D(X)|$. Camargo, Ordo\~nez and Ram\'irez excluded $2,4,5,8,9$ and asked whether every $k\ge256$ occurs. We prove that a positive integer $k$ equals $|\D(X)|$ for some metric continuum $X$ if and only if $k\notin\{2,4,5,8,9,16\}$. The finite cardinalities of $\D(X)$ are exactly the numbers of vertex sets inducing connected subgraphs of finite connected graphs; every finite connected graph is realized by copies of the Knaster continuum glued at points. We determine the values of this graph invariant without computer assistance. A short argument excludes $16$, and an explicit recursive family of graphs realizes every $k\ge17$ with the least possible number of vertices. Consequently, for $k\ge32$ the least number of minimal regular subcontinua of a continuum $X$ with $|\D(X)|=k$ is $\lfloor\log_2k\rfloor+1$. Programs check the explicit finite graph counts, and Theorem~A is formally verified in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A \emph{continuum} is a nonempty compact connected metric space. For a continuum $X$, let $C(X)$ be its hyperspace of nonempty subcontinua with the Hausdorff metric. A subcontinuum $A$ of $X$ is \emph{regular} if $A=\cl_X\intr_XA$, the closure in $X$ of the interior of $A$ in $X$. The hyperspace
\[
\D(X)=\{A\in C(X): A=\cl_X\intr_XA\}
\]
was introduced by Ordo\~nez \cite{Or18}. Since $X\in\D(X)$, always $|\D(X)|\ge1$. For example, every nondegenerate closed subinterval of $[0,1]$ is regular in $[0,1]$, so $\D([0,1])$ is infinite. At the other extreme, a continuum is \emph{indecomposable} if it is not the union of two proper subcontinua. Every proper subcontinuum of an indecomposable continuum has empty interior \cite[Chapter~XI]{Na}, so then $\D(X)=\{X\}$ \cite[Theorem~3.7]{Or18}. The hyperspace $\D(X)$ is compact if and only if it is finite \cite[Corollary~4.13]{Or18}. Further properties of $\D(X)$ and of the hyperspace of subcontinua with empty interior are studied in \cite{Or21}. Ordo\~nez posed the following problem \cite[Problem~4.14]{Or18}, repeated as \cite[Question~3.5]{CORa} and \cite[Pregunta~3.1.6]{Ra}.

\begin{question}\label{q:35}
For which $n\in\N$ does there exist a continuum $X$ such that $\D(X)$ has exactly $n$ elements?
\end{question}

Chains, cycles and bouquets of $n$ indecomposable continua give $n(n+1)/2$, $n(n-1)+1$ and $2^n-1$ regular subcontinua \cite[Proposition~4.15]{Or18}, \cite[Proposici\'on~3.1.7]{Ra}. An element of $\D(X)$ is \emph{minimal} if it contains no other element of $\D(X)$, that is, if it is minimal with respect to inclusion; we call it a \emph{minimal regular subcontinuum}. Camargo, Ordo\~nez and Ram\'irez \cite{CORa} showed that a finite $\D(X)$ is determined by its minimal elements, which have pairwise disjoint interiors and cover $X$ \cite[Theorem~3.16]{CORa}; this reduces the count to a problem about graphs. They proved $|\D(X)|\notin\{2,4,5,8,9\}$ \cite[Proposition~3.18]{CORa},\footnote{The abstract of \cite{CORa} and the outline at the end of its Section~1 also list $3$ among the excluded values. This is a misprint: $3$ occurs, for instance for two indecomposable continua meeting in one point \cite[Proposition~4.15]{Or18}, \cite[Proposition~3.17]{CORa}.} and a computer search over graphs with at most eight vertices showed that $16$ does not occur while every integer from $17$ to $255$ does \cite[Remark~3.20]{CORa}. They asked:

\begin{question}[{\cite[Question~3.21]{CORa}}]\label{q:321}
If $k\ge256$, does there exist a continuum $X$ such that $|\D(X)|=k$?
\end{question}

The thesis \cite[Pregunta~3.1.13]{Ra} asks whether $|\D(X)|=2^n$ for some $n>0$. Both questions are special cases of the problem of characterizing the spaces homeomorphic to some $\D(X)$ \cite[Problem~3.22]{CORa}.

For a finite simple graph $G$, a \emph{connected set} of $G$ is a nonempty set of vertices inducing a connected subgraph, and $c(G)$ denotes the number of connected sets. Singletons are connected sets and the empty set is not; distinct vertex sets are counted separately even when they induce isomorphic subgraphs. For a tree, $c(G)$ is the number of subtrees.

\begin{introtheorem}\label{thm:A}
For a positive integer $k$, the following are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is a continuum $X$ with $|\D(X)|=k$.
\item There is a finite connected graph $G$ with $c(G)=k$.
\item $k\notin\{2,4,5,8,9,16\}$.
\end{enumerate}
Moreover, for every $k\ge32$ the continuum in \textup{(1)} can be chosen as the union of $\lfloor\log_2k\rfloor+1$ copies of the Knaster continuum, any two of which meet in at most one point. No continuum with $|\D(X)|=k$ has fewer minimal regular subcontinua.
\end{introtheorem}

\begin{introcorollary}\label{cor:B}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The answer to Question~\ref{q:321} is yes for every $k\ge256$; in fact $|\D(X)|=k$ occurs for every $k\ge17$.
\item A finite metric space $S$ is homeomorphic to $\D(X)$ for some continuum $X$ if and only if $S$ is nonempty and $|S|\notin\{2,4,5,8,9,16\}$. This settles the finite case of \cite[Problem~3.22]{CORa}.
\item There is a continuum $X$ with $|\D(X)|=2^m$ if and only if $m=0$ or $m\ge5$. This answers \cite[Pregunta~3.1.13]{Ra}.
\end{enumerate}
\end{introcorollary}

The equivalence of (1) and (2) is Theorem~\ref{thm:reduction}. The implication (1)$\Rightarrow$(2) is the reduction of \cite{CORa}. For (2)$\Rightarrow$(1) we glue copies of the Knaster continuum along the edges of $G$ (Construction~\ref{con:XG}). The key step, Lemma~\ref{lem:key}, shows that a regular subcontinuum meeting the interior of a piece contains that piece. Its proof is direct; it does not use the discreteness hypothesis of \cite[Theorem~3.16]{CORa}, and it does not depend on where the attachment points lie. The equivalence of (2) and (3) is purely combinatorial (Sections~\ref{sec:small} and~\ref{sec:large}). The value $16$ is excluded by a short argument about spanning trees. Every $k\ge17$ is realized by a recursive construction. The construction uses cones, disjoint unions, a family of \emph{near-cones}, and seven small graphs. This part needs no computer, and it realizes $k$ with the least possible number of vertices. Theorem~A is formally verified in Lean (Section~\ref{sec:computation}).

For trees, the analogous problem was solved by Czabarka, Sz\'ekely and Wagner \cite{CSW}: every positive integer except $34$ explicit values, the largest being $89$, is the number of subtrees of some tree. Their theorem gives a second, computer-assisted route to the values $k\ge90$; we recomputed its computer-assisted parts (Section~\ref{sec:computation}). The invariant $c(G)$ is a specialization of the subgraph component polynomial of Tittmann, Averbouch and Makowsky \cite{TAM}, which counts the vertex sets of $G$ by their size and by the number of components of the induced subgraph: $c(G)$ is the number of vertex sets inducing exactly one component. To our knowledge, the inverse problem for $c(G)$ over general graphs has not been treated before. A companion note \cite{Ill} illustrates the construction on the examples $|\D(X)|=1,3,6,7,11,17$.

\section{Connected sets in graphs}\label{sec:graphs}

Graphs are finite and simple; they need not be connected, and the graph with no vertices is allowed. For a graph $G$, we write $|G|=|V(G)|$ for its order, and for $F\subseteq V(G)$, $G[F]$ is the induced subgraph. A \emph{connected set} is a nonempty $F$ with $G[F]$ connected. We write $c(G)$ for the number of connected sets, $c_v(G)$ for the number of connected sets containing a vertex $v$, and $\Tr{n}=n(n+1)/2$. If $G$ is a tree, a connected subgraph of $G$ is the induced subgraph on its vertex set, so $c(G)$ is the number of subtrees of $G$ in the sense of \cite{SW,CSW}.

For integers $a\le b$ we write $[a,b]=\{a,a+1,\dots,b\}$. For sets $A,B$ of integers and an integer $t$ we write $t+A=\{t+a:a\in A\}$ and $A+B=\{a+b:a\in A,\ b\in B\}$. A vertex is \emph{universal} if it is adjacent to every other vertex. The \emph{cone} over a graph $H$ is obtained by adding one new vertex adjacent to every vertex of $H$, which is then universal. A \emph{pendant vertex} is a vertex of degree one. A \emph{spider} consists of a vertex, its \emph{centre}, and paths, its \emph{legs}, each joined to the centre by an edge at one of its ends and otherwise disjoint from each other; the \emph{length} of a leg is its number of vertices, not counting the centre.

\begin{lemma}\label{lem:rules}
Let $G$, $H$ and $K$ be graphs.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $G$ is the disjoint union of $H$ and $K$, then $c(G)=c(H)+c(K)$.
\item If $H$ is a spanning subgraph of $G$, then $c(H)\le c(G)$. If some edge of $G$ is not an edge of $H$, then $c(H)<c(G)$.
\item Suppose that $G=G_1\cup G_2$ for subgraphs with $V(G_1)\cap V(G_2)=\{v\}$ and $E(G)=E(G_1)\cup E(G_2)$. Then
\[
c(G)=c_v(G_1)\,c_v(G_2)+c(G_1-v)+c(G_2-v).
\]
\item \textup{(Cone.)} If $G$ is the cone over $K$, then $c(G)=2^{|K|}+c(K)$.
\item \textup{(Almost-cone.)} Let $u$ be a vertex of $K$ of degree $d$ in $K$. If $G$ is obtained from $K$ by adding a vertex $w$ adjacent to every vertex of $K$ except $u$, then
\[
c(G)=c(K)+2^{|K|}-2^{|K|-1-d}.
\]
\item If $G$ is connected with $n\ge1$ vertices, then $\Tr{n}\le c(G)\le 2^n-1$. The lower bound is attained by the path $P_n$ and the upper bound by the complete graph $K_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A connected set lies in one component.

(b) Every connected set of $H$ is connected in $G$. If $uv$ is an edge of $G$ but not of $H$, then $\{u,v\}$ is connected in $G$ but not in $H$.

(c) No edge joins $G_1-v$ and $G_2-v$, so a connected set avoiding $v$ lies in $G_1-v$ or in $G_2-v$. Let $F$ be a connected set containing $v$, and put $F_i=F\cap V(G_i)$. A path in $G[F]$ between two vertices of $F_i$ stays in $V(G_i)$: it could leave $V(G_i)$ only through $v$, and it would have to return through $v$, which a path cannot do. So each $F_i$ is a connected set of $G_i$ containing $v$. Conversely, the union of a connected set of $G_1$ and one of $G_2$, both containing $v$, is connected. This gives a bijection between the connected sets of $G$ containing $v$ and such pairs $(F_1,F_2)$.

(d) and (e) We have $c(G)=c(K)+c_w(G)$, where $w$ is the added vertex and $c_w(G)$ is the number of sets $U\subseteq V(K)$ such that $\{w\}\cup U$ is connected. This happens if and only if every component of $K[U]$ contains a neighbour of $w$. In (d) this holds for all $2^{|K|}$ sets $U$. In (e) it fails exactly when $\{u\}$ is a component of $K[U]$, that is, when $u\in U$ and $U$ contains no neighbour of $u$. There are $2^{|K|-1-d}$ such sets.

(f) Let $S$ be a spanning tree of $G$. For vertices $x,y$, possibly equal, the vertex set of the $x$--$y$ path in $S$ is connected in $S$, hence in $G$. Its two ends are the vertices of degree at most one in $S$ restricted to this set, so distinct pairs $\{x,y\}$ give distinct sets. This gives $n+\binom n2=\Tr{n}$ connected sets. The connected sets of $P_n$ are its $\Tr{n}$ intervals. There are only $2^n-1$ nonempty sets, and all of them are connected in $K_n$.
\end{proof}

We record three families of formulas that follow from Lemma~\ref{lem:rules}.

\begin{example}\label{ex:formulas}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The star $K_{1,d}$ satisfies $c(K_{1,d})=2^d+d$. A spider whose legs have lengths $\ell_1,\dots,\ell_s$ satisfies $c=\prod_i(\ell_i+1)+\sum_i\Tr{\ell_i}$: a connected set containing the centre takes an initial segment of each leg, possibly empty, and a connected set avoiding the centre is an interval of one leg.
\item Attach $t_v\ge0$ pendant vertices at each vertex $v$ of a complete graph $K_a$. A connected set is either a single pendant vertex, or meets the clique in a nonempty set $Q$, together with any pendant vertices attached at $Q$. Hence $c=\prod_v(1+2^{t_v})-1+\sum_vt_v$.
\item Let $\Phi$ be a disjoint union of stars $K_{1,s_1},\dots,K_{1,s_p}$ with $s_i\ge1$ and at most $n$ vertices in all, and let $K_n-\Phi$ be the complete graph on $n$ vertices with the edges of a copy of $\Phi$ removed. A set $U$ is disconnected in $K_n-\Phi$ if and only if $U=A\cup B$ with $A,B$ nonempty and disjoint and all pairs in $A\times B$ edges of $\Phi$. This complete bipartite subgraph of $\Phi$ is connected, so it lies in one star, and then $A$ or $B$ is the centre alone. Hence
\[
c(K_n-\Phi)=2^n-1-\sum_i(2^{s_i}-1).
\]
\end{enumerate}
\end{example}

\section{From finite hyperspaces to graphs}\label{sec:reduction}

Throughout this section, closures, interiors and boundaries without a subscript are taken in the ambient continuum, which is $X$ in Sections~\ref{subsec:unions} and~\ref{subsec:necessity} and $X_G$ in Section~\ref{subsec:realization}. Relative operations carry a subscript, as in $\cl_K$, $\intr_{N_i}$ or $\bd_K$.

\subsection{Unions of continua}\label{subsec:unions}
A subset $A$ of a space is \emph{regular closed} if $A=\cl\intr A$; no connectedness is required. Thus $\D(X)$ consists of the regular closed subcontinua of $X$. Let $A_1,\dots,A_k$ be subcontinua of a continuum. Their \emph{intersection graph} $\Gamma$ has vertex set $\{1,\dots,k\}$, with $i\sim j$ when $i\ne j$ and $A_i\cap A_j\ne\emptyset$. For $\emptyset\ne F\subseteq\{1,\dots,k\}$ put $A_F=\bigcup_{i\in F}A_i$.

\begin{lemma}\label{lem:union}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A_F$ is connected if and only if $F$ is a connected set of $\Gamma$.
\item A finite union of regular closed sets is regular closed.
\item If the sets $A_i$ are regular closed and nonempty, with pairwise disjoint interiors, then $F\mapsto A_F$ is injective on nonempty sets $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\Gamma[F]$ is disconnected, split $F=F_1\sqcup F_2$ with no edge between $F_1$ and $F_2$. Then $A_F$ is the union of the disjoint nonempty closed sets $A_{F_1}$ and $A_{F_2}$. If $\Gamma[F]$ is connected, add the sets $A_i$ one at a time, each meeting the union already built. A union of two intersecting connected sets is connected.

(b) If $R_1,\dots,R_p$ are regular closed, then $R_j=\cl\intr R_j\subseteq\cl\intr\bigcup_lR_l$ for each $j$. The reverse inclusion holds because the union is closed.

(c) Suppose $A_F=A_{F'}$ and $i\in F\setminus F'$. The nonempty open set $\intr A_i$ is contained in $A_{F'}=\cl\bigcup_{j\in F'}\intr A_j$, so it meets $\intr A_j$ for some $j\in F'$. Since $j\ne i$, this contradicts the disjointness of interiors.
\end{proof}

\subsection{Necessity}\label{subsec:necessity}

\begin{proposition}\label{prop:necessity}
Let $X$ be a continuum with $\D(X)$ finite. Then $|\D(X)|=c(\Gamma)$ for a finite connected graph $\Gamma$, namely the intersection graph of the minimal elements of $\D(X)$.
\end{proposition}

\begin{proof}
A finite subset of the metric space $C(X)$ is discrete, so \cite[Theorem~3.16]{CORa} applies. It gives minimal elements $N_1,\dots,N_k$ of $\D(X)$ with pairwise disjoint interiors and $X=\bigcup_iN_i$. By \cite[Proposition~3.15]{CORa}, every $K\in\D(X)$ satisfies
\begin{equation}\label{eq:31}
K=\bigcup\{N_i: K\cap\intr N_i\ne\emptyset\}.
\end{equation}
This is equation (3.1) of \cite{CORa}. Proposition~3.15 of \cite{CORa} gives the inclusion $\supseteq$; we include the reverse inclusion. Each $N_i$ is regular, so $X=\cl\bigcup_i\intr N_i$, and the open set $\bigcup_i\intr N_i$ is dense. Hence $\intr K\cap\bigcup_i\intr N_i$ is dense in $\intr K$. Every point of it lies in some $N_i$ with $K\cap\intr N_i\ne\emptyset$. Taking closures and using $K=\cl\intr K$ gives $\subseteq$.

Let $\Gamma$ be the intersection graph of $N_1,\dots,N_k$. By Lemma~\ref{lem:union}, the map $F\mapsto N_F$ sends connected sets of $\Gamma$ injectively into $\D(X)$. By \eqref{eq:31} it is onto: for $K\in\D(X)$ the set $F=\{i:K\cap\intr N_i\ne\emptyset\}$ is nonempty, $K=N_F$, and $F$ is connected by Lemma~\ref{lem:union}(a). Finally, $\Gamma$ is connected because $N_{\{1,\dots,k\}}=X$ is connected. The $N_i$ are all the minimal elements of $\D(X)$: if $M\in\D(X)$ is minimal, then \eqref{eq:31} gives $N_i\subseteq M$ for some $i$, so $M=N_i$.
\end{proof}

\begin{remark}[Where discreteness is used]\label{rem:discrete}
The proofs of \cite[Propositions~3.14 and~3.15 and Theorem~3.16]{CORa} use the following statement about a regular subcontinuum $Y$ of $X$:
\begin{quote}
if $\D(Y)$ is finite, then every proper element of $\D(Y)$ is contained in an inclusion-maximal proper element of $\D(Y)$.
\end{quote}
For a finite family this is immediate, and if $\D(Y)=\{Y\}$ it is vacuous. When $\D(X)$ is finite, so is $\D(Y)$ for every $Y\in\D(X)$, because $\D(Y)=\{A\in\D(X):A\subseteq Y\}$ \cite[Lema~3.2.8]{Ra}. In \cite{CORa}, Theorem~3.16 assumes that $\D(X)$ is discrete, and this hypothesis enters its proof and the proofs of Propositions~3.14 and~3.15 only through \cite[Corollary~3.13]{CORa}, which provides the statement above. That corollary is applied to $\D(Y)$, where $Y$ is $X$ or a regular subcontinuum of $X$, such as $N_1\cup N_2$, $A\cup N$ or $K_1$ in the notation of \cite{CORa}, and always to a proper element of $\D(Y)$. Here ``maximal'' must mean maximal in $\D(Y)\setminus\{Y\}$, as in \cite[Definici\'on~3.1.10]{Ra}; read literally, \cite[Definition~3.8]{CORa} would make $Y$ itself maximal. With this reading we checked the proofs of \cite[Lemma~3.9, Propositions~3.14 and~3.15, and Theorem~3.16]{CORa} line by line for finite $\D(X)$. The Lean formalization of Section~\ref{sec:computation} also proves Proposition~3.15 and Theorem~3.16 of \cite{CORa} for finite $\D(X)$ directly.
\end{remark}

\subsection{Realization}\label{subsec:realization}

\begin{construction}\label{con:XG}
Let $Q$ be a nondegenerate indecomposable continuum, for instance the Knaster bucket-handle continuum (Figure~\ref{fig:XG}). Recall that every proper subcontinuum of $Q$ has empty interior in $Q$ \cite[Chapter~XI]{Na}, \cite[Teorema~1.1.17]{Ra}, and that $Q$ has no isolated points, so every nonempty open subset of $Q$ is infinite. Let $G$ be a finite connected graph with vertex set $\{1,\dots,k\}$ and edge set $E$. If $k=1$, put $X_G=Q$. Otherwise proceed in four steps.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Take a copy $Q_i$ of $Q$ for each vertex $i$, and let $Y$ be the disjoint union of $Q_1,\dots,Q_k$; it is a compact metric space.
\item For each edge $ij\in E$ choose a point $p_{ij}\in Q_i$ and a point $p_{ji}\in Q_j$, so that the points chosen in each copy $Q_i$, one for each edge at $i$, are distinct.
\item Let $\sim$ identify $p_{ij}$ with $p_{ji}$ for every edge, and let $X_G=Y/{\sim}$, with quotient map $q$.
\item Put
\[
N_i=q(Q_i),\qquad B_i=\{q(p_{ij}): ij\in E\}.
\]
\end{enumerate}
The points of $B_i$ are the \emph{attachment points} of $N_i$: at $q(p_{ij})$ the pieces $N_i$ and $N_j$ are joined. An identification merges two points into one; it adds no arc between them. The distinctness in step~(2) ensures that each class of $\sim$ is a singleton or a pair $\{p_{ij},p_{ji}\}$ with points in two different copies: no three pieces share a point, and no two points of the same copy are identified.
\end{construction}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{scope}[shift={(-4.2,0.6)}]
\coordinate (g1) at (0,0); \coordinate (g2) at (1.4,0); \coordinate (g3) at (0.7,1.2); \coordinate (g4) at (0.7,2.4);
\draw (g1)--(g2)--(g3)--(g1) (g3)--(g4);
\foreach \v/\l in {g1/1,g2/2,g3/3,g4/4} {\fill (\v) circle[radius=2pt];}
\node[below left] at (g1) {$1$}; \node[below right] at (g2) {$2$};
\node[right] at (g3) {$3$}; \node[right] at (g4) {$4$};
\node at (0.7,-0.8) {$G$};
\end{scope}
\begin{scope}[line width=0.25pt]
\begin{scope}[shift={(0,0)},scale=2]\knaster\end{scope}
\begin{scope}[shift={(2.6,0)},scale=2]\knaster\end{scope}
\begin{scope}[shift={(1.3,1.7)},scale=2]\knaster\end{scope}
\begin{scope}[shift={(1.3,3.4)},scale=2]\knaster\end{scope}
\end{scope}
\node at (1,-0.55) {$N_1$}; \node at (3.6,-0.55) {$N_2$}; \node at (3.75,2.0) {$N_3$}; \node at (3.75,3.7) {$N_4$};
\coordinate (a12) at (2,0); \coordinate (a21) at (2.6,0);
\coordinate (a13) at (1,1); \coordinate (a31) at (1.3,1.7);
\coordinate (a23) at (3.6,1); \coordinate (a32) at (3.3,1.7);
\coordinate (a34) at (2.3,2.7); \coordinate (a43) at (1.3,3.4);
\foreach \p in {a12,a21,a13,a31,a23,a32,a34,a43} {\fill (\p) circle[radius=1.6pt];}
\draw[densely dashed,red!70!black] (a12)--(a21) (a13)--(a31) (a23)--(a32) (a34)--(a43);
\end{tikzpicture}
\caption{Construction~\ref{con:XG} for the paw $G$, a triangle with one pendant vertex. Each piece $N_i$ is a copy of the Knaster bucket-handle continuum, drawn at a finite stage of its construction. Dashed segments indicate point identifications: the two dots at the ends of a segment become one point of $X_G$, and the segments are not part of $X_G$. The attachment points on a piece are distinct and may be chosen anywhere.}
\label{fig:XG}
\end{figure}

\begin{lemma}\label{lem:XG}
Let $k\ge2$. In Construction~\ref{con:XG}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X_G$ is a continuum;
\item $q$ restricts to an embedding of each $Q_i$, so $N_i$ is homeomorphic to $Q$;
\item for $i\ne j$, $N_i\cap N_j=\{q(p_{ij})\}$ if $ij\in E$, and $N_i\cap N_j=\emptyset$ otherwise;
\item $\intr N_i=N_i\setminus B_i$, and this set is dense in $N_i$;
\item each $N_i$ belongs to $\D(X_G)$, and the sets $\intr N_i$ are pairwise disjoint.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $P$ be the finite set of chosen points and $d$ a metric on $Y$. The classes of $\sim$ are the pairs $\{p_{ij},p_{ji}\}$ and the singletons. A subset of $Y$ is \emph{saturated} if it contains every class of $\sim$ that it meets. By the definition of the quotient topology, $q$ maps saturated open sets onto open sets.

(a) \emph{Compactness.} $X_G=q(Y)$ is a continuous image of the compact space $Y$.

\emph{The map $q$ is closed.} For closed $C\subseteq Y$, the saturation $q^{-1}(q(C))$ is $C$ together with finitely many points, hence closed.

\emph{Hausdorff.} Let $\xi\ne\eta$ be two classes, and let $\varepsilon>0$ be smaller than half the least distance between distinct points of the finite set $\xi\cup\eta\cup P$. The $\varepsilon$-neighbourhoods of $\xi$ and of $\eta$ are disjoint. Each of them contains no point of $P$ outside $\xi$, respectively $\eta$, so they are saturated, and their images are disjoint open sets.

\emph{Metrizability.} Let $\mathcal B$ be a countable base of $Y$ closed under finite unions. Every fibre of $q$ is finite, so if $z\in W$ with $W$ open in $X_G$, some $V\in\mathcal B$ satisfies $q^{-1}(z)\subseteq V\subseteq q^{-1}(W)$, and then $z\in X_G\setminus q(Y\setminus V)\subseteq W$. As $q$ is closed, these sets form a countable base of $X_G$. A compact Hausdorff space with a countable base is metrizable by Urysohn's theorem.

\emph{Connectedness.} The sets $N_i$ are connected, $N_i\cap N_j\neq\emptyset$ for $ij\in E$, and $G$ is connected, so $X_G=\bigcup_iN_i$ is connected (Lemma~\ref{lem:union}(a)).

(b) No two points of $Q_i$ are identified, and a continuous injection of a compact space into a Hausdorff space is an embedding.

(c) A point of $N_i\cap N_j$ is a class meeting $Q_i$ and $Q_j$; the only such class is $\{p_{ij},p_{ji}\}$, which exists exactly when $ij\in E$.

(d) The set $Q_i\setminus P$ is open in $Y$ and saturated, so its image $N_i\setminus B_i$ is open in $X_G$. A point $q(p_{ij})\in B_i$ is not interior to $N_i$: each of its neighbourhoods contains the images of infinitely many points of $Q_j$ near $p_{ji}$, and only one point of $Q_j$ maps into $N_i$. Density holds because $B_i$ is finite and $N_i$ has no isolated points.

(e) By (d), $\cl\intr N_i=N_i$. If $i\ne j$, then $\intr N_i\cap\intr N_j\subseteq(N_i\cap N_j)\setminus B_i=\emptyset$ by (c).
\end{proof}

We use the boundary bumping theorem in the following form.

\begin{lemma}[Boundary bumping]\label{lem:bb}
Let $K$ be a continuum and let $A$ be a nonempty proper closed subset of $K$. Then every component of $A$ meets $\bd_KA$.
\end{lemma}

\begin{proof}
This is a form of the boundary bumping theorem \cite[Chapter~V]{Na}; we include the short proof. Since $A$ is closed, $\bd_KA=A\setminus\intr_KA$. Suppose that a component $C$ of $A$ satisfies $C\subseteq\intr_KA$. In the compact space $A$, the component $C$ is the intersection of the subsets of $A$ that are open and closed in $A$ and contain $C$ \cite[Theorem~6.1.23]{En}. The compact set $A\setminus\intr_KA$ is covered by the complements of these sets, so finitely many of them have an intersection $D$ with $C\subseteq D\subseteq\intr_KA$, and $D$ is open and closed in $A$. Then $D$ is closed in $K$. Also $D=O\cap A$ for some open $O\subseteq K$, so $D=O\cap\intr_KA$ is open in $K$. As $\emptyset\ne D\subseteq A\ne K$, this contradicts the connectedness of $K$.
\end{proof}

The next lemma is the key step. The intersection $K\cap N_i$ of a regular subcontinuum $K$ with a piece need not be connected, so the indecomposability of $N_i$ cannot be applied to it directly. Boundary bumping shows that $K\cap N_i$ has only finitely many components, each containing an attachment point. If every component were a proper subcontinuum of $N_i$, their union would be nowhere dense in $N_i$, while the regularity of $K$ forces $K\cap N_i$ to contain a nonempty open subset of $N_i$.

\begin{lemma}[Key lemma]\label{lem:key}
Let $K\in\D(X_G)$ and $1\le i\le k$. If $K\cap\intr N_i\ne\emptyset$, then $N_i\subseteq K$.
\end{lemma}

\begin{proof}
For $k=1$ this is the indecomposability of $Q$, so let $k\ge2$. Since $K$ is regular, $\intr K$ is dense in $K$; as $\intr N_i$ is an open set meeting $K$, it meets $\intr K$. So $W=\intr K\cap\intr N_i$ is nonempty. It is open in $X_G$, hence open in $N_i$. Put $A=K\cap N_i$, a closed subset of $K$ containing $W$.

If $K\subseteq N_i$, then $K$ is a subcontinuum of $N_i$ with nonempty interior in $N_i$. Since $N_i$ is indecomposable, $K=N_i$.

Suppose $K\not\subseteq N_i$. Then $A$ is a nonempty proper closed subset of the continuum $K$. Every point of $A$ outside $B_i$ belongs to $K\cap\intr N_i$, which is open in $K$ and contained in $A$. Consequently $\bd_KA\subseteq B_i$. By Lemma~\ref{lem:bb}, every component of $A$ meets $B_i$. Distinct components are disjoint, so $A$ has at most $|B_i|$ components, and each of them is a subcontinuum of $N_i$. If all of them were proper subcontinua of $N_i$, each would be nowhere dense in $N_i$ by indecomposability, and so would their finite union $A$. This contradicts $W\subseteq A$. Thus some component of $A$ equals $N_i$, and $N_i\subseteq K$.
\end{proof}

\begin{proposition}\label{prop:realization}
For every finite connected graph $G$,
\[
\D(X_G)=\Bigl\{\bigcup_{i\in F}N_i: F \text{ a connected set of } G\Bigr\},
\]
and distinct connected sets give distinct elements. In particular $|\D(X_G)|=c(G)$.
\end{proposition}

\begin{proof}
The case $k=1$ is $\D(Q)=\{Q\}$. Let $k\ge2$. By Lemma~\ref{lem:XG}(c), the intersection graph of $N_1,\dots,N_k$ is $G$. By Lemma~\ref{lem:union} and Lemma~\ref{lem:XG}(e), for every connected set $F$ the set $N_F$ is a regular subcontinuum, and $F\mapsto N_F$ is injective. Conversely, let $K\in\D(X_G)$ and $F=\{i:K\cap\intr N_i\ne\emptyset\}$. By Lemma~\ref{lem:key}, $N_F\subseteq K$. The set $\bigcup_i\intr N_i=X_G\setminus(B_1\cup\dots\cup B_k)$ is the complement of a finite set in a space without isolated points, so $\intr K\cap\bigcup_i\intr N_i$ is dense in $\intr K$. This set is contained in $N_F$. Therefore $K=\cl\intr K\subseteq N_F$. So $K=N_F$; moreover $F\ne\emptyset$, and $F$ is connected by Lemma~\ref{lem:union}(a).
\end{proof}

\begin{remark}[Position of the attachment points]\label{rem:composants}
Recall that the \emph{composant} of a point $x$ in a continuum is the union of all proper subcontinua containing $x$. Lemma~\ref{lem:key} does not depend on where the attachment points lie, but the choice of attachment points does affect which proper subcontinua $X_G$ has. If two attachment points $q(p_{ij})$ and $q(p_{il})$ of $N_i$ lie in one composant of $N_i$, then a proper subcontinuum $C$ of $N_i$ contains both, and $L=N_j\cup C\cup N_l$ is a subcontinuum of $X_G$ that is not a union of pieces. It is not regular. The set $\intr L\setminus(N_j\cup N_l)$ is open in $X_G$ and contained in $C$, hence open in $N_i$, and it is empty because $C$ is nowhere dense in $N_i$. So $\cl\intr L\subseteq N_j\cup N_l$ misses the nonempty set $C\setminus(N_j\cup N_l)$. Thus attachment points in a common composant create additional subcontinua, but the regular subcontinua are still exactly the connected unions of pieces. What matters is that each $B_i$ is finite: this bounds the number of components of $K\cap N_i$ in Lemma~\ref{lem:key}. In the construction of \cite{AA}, with countably many attachment points on a piece, the composants do matter.
\end{remark}

\begin{theorem}\label{thm:reduction}
The set of finite cardinalities of hyperspaces $\D(X)$, over all continua $X$, equals the set of values $c(G)$ over all finite connected graphs $G$.
\end{theorem}

\begin{proof}
Combine Propositions~\ref{prop:necessity} and~\ref{prop:realization}.
\end{proof}

\section{The values up to sixteen}\label{sec:small}

For $m\ge0$ let
\begin{align*}
\Lam_m&=\{c(K): K\text{ a graph with exactly }m\text{ vertices}\},\\
V_m&=\{c(G): G\text{ a connected graph with exactly }m\text{ vertices}\},
\end{align*}
so that $\Lam_0=\{0\}$ and $V_m\subseteq\Lam_m$. By Lemma~\ref{lem:rules}(f), $V_m\subseteq[\Tr{m},2^m-1]$.

\begin{lemma}\label{lem:upto4}
$V_1=\{1\}$, $V_2=\{3\}$, $V_3=\{6,7\}$ and $V_4=\{10,11,12,13,14,15\}$.
\end{lemma}

\begin{proof}
Up to isomorphism, the connected graphs on at most three vertices are $K_1$, $K_2$, $P_3$ and $K_3$, and the six connected graphs on four vertices are the path, the star, the paw (a triangle with one pendant vertex), the cycle, the diamond ($K_4$ minus an edge) and $K_4$. Lemma~\ref{lem:rules} and Example~\ref{ex:formulas} give $10$, $11$, $12$, $13$, $14$ and $15$. For the cycle, the connected sets are the $12$ proper cyclic intervals of vertices together with the whole vertex set. These agree with \cite[Figure~3]{CORa}.
\end{proof}

\begin{proposition}\label{prop:no16}
No connected graph $G$ satisfies $c(G)=16$.
\end{proposition}

\begin{proof}
Let $G$ be connected with $n$ vertices and $c(G)=16$. By Lemma~\ref{lem:rules}(f), $\Tr{n}\le16$, so $n\le5$, and $2^n-1\ge16$, so $n\ge5$. Thus $n=5$. The trees on five vertices are the path $P_5$, the spider with legs of lengths $2$, $1$ and $1$, and the star $K_{1,4}$. By Example~\ref{ex:formulas}(i) they have $c=15$, $3\cdot2\cdot2+3+1+1=17$ and $2^4+4=20$. Let $S$ be a spanning tree of $G$. If $S$ is the spider or the star, then $c(G)\ge c(S)\ge17$ by Lemma~\ref{lem:rules}(b).

Suppose $S=P_5$, with vertices $v_1,\dots,v_5$ in order, and $G\ne P_5$. Then $G$ contains $P_5$ plus a chord $v_av_b$ with $b\ge a+2$. A set that is connected in $P_5+v_av_b$ but not in $P_5$ consists of two intervals of the path, one containing $v_a$ and the other containing $v_b$, separated by at least one vertex. So these sets are $\{v_\alpha,\dots,v_x\}\cup\{v_y,\dots,v_\beta\}$ with $\alpha\le a\le x$ and $x+2\le y\le b\le\beta$. The outer ends can be chosen in $a$ ways ($1\le\alpha\le a$) and in $6-b$ ways ($b\le\beta\le5$). The inner ends must satisfy $a\le x$, $x+2\le y\le b$, which leaves $\Tr{b-a-1}$ choices. Thus the chord adds $a(6-b)\Tr{b-a-1}$ connected sets. For the six possible chords $(a,b)=(1,3)$, $(2,4)$, $(3,5)$, $(1,4)$, $(2,5)$, $(1,5)$ this number is $3$, $4$, $3$, $6$, $6$, $6$, so it is always at least $3$. Hence $c(G)\ge c(P_5+v_av_b)\ge18$ by Lemma~\ref{lem:rules}(b). In every case $c(G)\ne16$.
\end{proof}

Table~\ref{tab:n5} lists representatives of the $21$ isomorphism classes of connected graphs on five vertices; with Lemma~\ref{lem:upto4} it covers all $31$ classes of connected graphs with at most five vertices. It confirms that $V_5=\{15\}\cup[17,24]\cup[26,31]$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rlr@{\qquad}rlr}
\toprule
& edges & $c$ & & edges & $c$\\
\midrule
1 & 04 13 23 24 & 15 & 12 & 03 04 12 14 23 34 & 24\\
2 & 04 14 23 34 & 17 & 13 & 04 12 13 14 23 24 34 & 24\\
3 & 04 12 13 23 34 & 18 & 14 & 03 04 13 14 23 24 & 26\\
4 & 04 13 23 24 34 & 19 & 15 & 03 04 12 14 23 24 34 & 26\\
5 & 04 14 24 34 & 20 & 16 & 03 04 13 14 23 24 34 & 27\\
6 & 04 14 23 24 34 & 21 & 17 & 03 04 12 13 14 23 24 & 27\\
7 & 04 13 14 23 24 & 21 & 18 & 03 04 12 13 14 23 24 34 & 28\\
8 & 03 04 12 14 23 & 21 & 19 & 02 03 04 12 13 14 24 34 & 29\\
9 & 04 12 13 23 24 34 & 22 & 20 & 02 03 04 12 13 14 23 24 34 & 30\\
10 & 03 04 12 14 24 34 & 22 & 21 & all ten edges & 31\\
11 & 04 13 14 23 24 34 & 23 &  &  & \\
\bottomrule
\end{tabular}
\caption{Representatives of the $21$ isomorphism classes of connected graphs on five vertices, with their values of $c$. Each representative is the canonical labeled graph of Appendix~\ref{app:witnesses}, on the vertex set $\{0,1,2,3,4\}$; the edge $ij$ is written $ij$. The value $16$ does not occur; the value $25$ first occurs on six vertices.}
\label{tab:n5}
\end{table}

\begin{corollary}\label{cor:upto16}
The values of $c$ on connected graphs that are at most $16$ are $1$, $3$, $6$, $7$ and the integers from $10$ to $15$.
\end{corollary}

\begin{proof}
Graphs with at least six vertices have $c\ge21$ by Lemma~\ref{lem:rules}(f). Apply Lemma~\ref{lem:upto4}, Proposition~\ref{prop:no16} and the bound $c\ge15$ for five vertices.
\end{proof}

\section{Every integer at least seventeen}\label{sec:large}

The construction works with all graphs, not only connected ones. The reason is the cone of Lemma~\ref{lem:rules}(d). If $H$ has $m-1$ vertices and $c(H)=x$, then the cone over $H$ is a connected graph on $m$ vertices with $c=2^{m-1}+x$. So the natural auxiliary object is the set $\Lam_m$ of values of $c$ on all graphs with $m$ vertices. Cones alone do not suffice. Every graph on $m-1$ vertices has at least $m-1$ connected sets, its singletons, so cones give only values $2^{m-1}+x$ with $x\ge m-1$. They miss the $m-1$ values from $2^{m-1}$ to $2^{m-1}+m-2$, at the bottom of the interval $[2^{m-1},2^m-1]$. The near-cones defined below fill this gap.

\subsection{Three rules and seven small graphs}

\begin{definition}\label{def:nearcone}
Let $d\ge1$, $r\ge0$, and let $R$ be a graph with $r$ vertices. The \emph{near-cone} $N(d,R)$ is obtained as follows: take a star $K_{1,d}$ with centre $u$ and leaves $\ell_1,\dots,\ell_d$ and a disjoint copy of $R$, and add a vertex $w$ adjacent to every vertex except $u$ (Figure~\ref{fig:nearcone}). Formally, its vertices are $u$, $\ell_1,\dots,\ell_d$, $w$ and the vertices of $R$, and its edges are those of $R$, the edges $u\ell_t$ and $w\ell_t$ for $1\le t\le d$, and the edges joining $w$ to every vertex of $R$. Thus $N(d,R)$ is connected and has $m=d+r+2$ vertices.
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[v/.style={circle,fill,inner sep=1.5pt}]
\node[v,label=left:$u$] (u) at (0,0) {};
\node[v,label=above:$\ell_1$] (l1) at (1.6,1.1) {};
\node[v,label=above:$\ell_2$] (l2) at (1.6,0.4) {};
\node at (1.6,-0.25) {$\vdots$};
\node[v,label=below:$\ell_d$] (ld) at (1.6,-1.1) {};
\node[v,label=above:$w$] (w) at (3.2,0) {};
\draw (5.2,0) ellipse (1.1 and 0.9);
\node at (5.6,0.55) {$R$};
\foreach \y [count=\i] in {0.5,0.1,-0.3,-0.6} {\node[v] (r\i) at (4.75,\y) {}; \draw (w)--(r\i);}
\foreach \l in {l1,l2,ld} {\draw (u)--(\l)--(w);}
\draw[dotted,gray] (u) .. controls (1.6,-2.0) and (2.6,-1.3) .. (w);
\node[gray] at (2.5,-1.85) {\footnotesize no edge};
\end{tikzpicture}
\caption{The near-cone $N(d,R)$. The vertex $w$ is joined to $\ell_1,\dots,\ell_d$ and to every vertex of $R$; the centre $u$ of the star is joined only to the $\ell_t$.}
\label{fig:nearcone}
\end{figure}

\begin{lemma}\label{lem:threerules}
Let $m\ge1$.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item[\textup{(U)}] If $x\in V_a$ and $y\in\Lam_{m-a}$ with $1\le a\le m$, then $x+y\in\Lam_m$. In particular $\Lam_{m-1}+1\subseteq\Lam_m$.
\item[\textup{(C)}] $2^{m-1}+\Lam_{m-1}\subseteq V_m$.
\item[\textup{(N)}] If $d\ge1$, $r\ge0$ and $d+r+2=m$, then $2^{m-1}-2^r+2^d+d+\Lam_r\subseteq V_m$. More precisely,
\[
c(N(d,R))=2^{m-1}-2^r+2^d+d+c(R).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(U) is Lemma~\ref{lem:rules}(a) (add a disjoint connected graph, for instance an isolated vertex), and (C) is Lemma~\ref{lem:rules}(d).

For (N), let $G=N(d,R)$ and count its connected sets according to whether they contain $w$. The connected sets avoiding $w$ are those of $G-w=K_{1,d}\sqcup R$; there are $2^d+d+c(R)$ of them, by Lemma~\ref{lem:rules}(a) and Example~\ref{ex:formulas}(i). The sets containing $w$ are the $2^{m-1}$ sets $\{w\}\cup U$ with $U\subseteq V(G)\setminus\{w\}$. Since $w$ is adjacent to every vertex other than $u$, and $u$ is adjacent only to the leaves, such a set is disconnected exactly when $U$ contains $u$ but no leaf $\ell_t$. There are $2^r$ such sets $U$: they contain $u$, no leaf, and an arbitrary set of vertices of $R$. Hence $c(G)=2^d+d+c(R)+2^{m-1}-2^r$. This is also the case $K=K_{1,d}\sqcup R$ of Lemma~\ref{lem:rules}(e).
\end{proof}

\begin{lemma}\label{lem:sporadic}
The seven graphs of Table~\ref{tab:sporadic} and Figure~\ref{fig:sporadic} have the stated values. Hence $19\in V_5$; $25,32,35,57\in V_6$; and $67,90\in V_7$.
\end{lemma}

\begin{table}[ht]
\centering
\small
\begin{tabular}{r c p{7.3cm} p{4.6cm}}
\toprule
$c$ & $m$ & graph & count\\
\midrule
19 & 5 & triangle $xyz$ with one pendant vertex at $x$ and one at $y$ & Ex.~\ref{ex:formulas}(ii): $3\cdot3\cdot2-1+2$\\
32 & 6 & triangle $xyz$ with two pendant vertices at $x$ and one at $y$ & Ex.~\ref{ex:formulas}(ii): $5\cdot3\cdot2-1+3$\\
35 & 6 & $K_4$ minus an edge $ab$, with one pendant vertex at $a$ and one at a vertex $z$ of degree $3$ & see the proof\\
57 & 6 & $K_6$ minus two disjoint paths with three vertices each & Ex.~\ref{ex:formulas}(iii): $63-3-3$\\
67 & 7 & $K_{2,3}$ with two pendant vertices at a vertex $x$ of the larger side & Lem.~\ref{lem:rules}(c): $13\cdot4+13+2$\\
90 & 7 & $K_6$ minus two edges $va$, $vb$, with a pendant vertex at $v$ & Lem.~\ref{lem:rules}(c): $29\cdot2+31+1$\\
\midrule
25 & 6 & spider with legs of lengths $1$, $2$, $2$ & Ex.~\ref{ex:formulas}(i): $2\cdot3\cdot3+1+3+3$\\
\bottomrule
\end{tabular}
\caption{The sporadic graphs, drawn in Figure~\ref{fig:sporadic}. The six graphs above the line fill the gaps left by the rules (U), (C) and (N) in Lemma~\ref{lem:base} (Remark~\ref{rem:sharpbase}). The spider below the line realizes $25$ on six vertices (Corollary~\ref{cor:all17}).}
\label{tab:sporadic}
\end{table}

\begin{figure}[ht]
\centering
\begin{minipage}[b]{0.24\textwidth}\centering
\begin{tikzpicture}[scale=1.0,v/.style={circle,fill,inner sep=1.4pt}]
\node[v] (x) at (0.000,0.000) {};
\node[v] (y) at (1.000,0.000) {};
\node[v] (z) at (0.500,0.850) {};
\node[v] (p1) at (-0.600,-0.400) {};
\node[v] (p2) at (1.600,-0.400) {};
\draw (x)--(y) (x)--(z) (y)--(z) (x)--(p1) (y)--(p2);
\node[below] at (x) {\footnotesize$x$};
\node[below] at (y) {\footnotesize$y$};
\node[above] at (z) {\footnotesize$z$};
\end{tikzpicture}
\\[2pt]{\small $c=19$, $m=5$}
\end{minipage}\hfill
\begin{minipage}[b]{0.24\textwidth}\centering
\begin{tikzpicture}[scale=1.0,v/.style={circle,fill,inner sep=1.4pt}]
\node[v] (x) at (0.000,0.000) {};
\node[v] (y) at (1.000,0.000) {};
\node[v] (z) at (0.500,0.850) {};
\node[v] (p1) at (-0.600,-0.450) {};
\node[v] (p2) at (-0.600,0.350) {};
\node[v] (p3) at (1.600,-0.400) {};
\draw (x)--(y) (x)--(z) (y)--(z) (x)--(p1) (x)--(p2) (y)--(p3);
\node[below] at (x) {\footnotesize$x$};
\node[below] at (y) {\footnotesize$y$};
\node[above] at (z) {\footnotesize$z$};
\end{tikzpicture}
\\[2pt]{\small $c=32$, $m=6$}
\end{minipage}\hfill
\begin{minipage}[b]{0.24\textwidth}\centering
\begin{tikzpicture}[scale=1.0,v/.style={circle,fill,inner sep=1.4pt}]
\node[v] (a) at (0.000,0.500) {};
\node[v] (b) at (1.200,0.500) {};
\node[v] (z) at (0.600,1.100) {};
\node[v] (t) at (0.600,-0.100) {};
\node[v] (pa) at (-0.600,0.500) {};
\node[v] (pz) at (0.600,1.700) {};
\draw (a)--(z) (a)--(t) (b)--(z) (b)--(t) (z)--(t) (a)--(pa) (z)--(pz);
\node[above left] at (a) {\footnotesize$a$};
\node[right] at (b) {\footnotesize$b$};
\node[right] at (z) {\footnotesize$z$};
\end{tikzpicture}
\\[2pt]{\small $c=35$, $m=6$}
\end{minipage}\hfill
\begin{minipage}[b]{0.24\textwidth}\centering
\begin{tikzpicture}[scale=1.0,v/.style={circle,fill,inner sep=1.4pt}]
\node[v] (h0) at (0.000,0.750) {};
\node[v] (h1) at (-0.650,0.375) {};
\node[v] (h2) at (-0.650,-0.375) {};
\node[v] (h3) at (-0.000,-0.750) {};
\node[v] (h4) at (0.650,-0.375) {};
\node[v] (h5) at (0.650,0.375) {};
\draw (h0)--(h2) (h0)--(h3) (h0)--(h4) (h0)--(h5) (h1)--(h3) (h1)--(h4) (h1)--(h5) (h2)--(h3) (h2)--(h4) (h2)--(h5) (h3)--(h5);
\end{tikzpicture}
\\[2pt]{\small $c=57$, $m=6$}
\end{minipage}
\\[10pt]
\begin{minipage}[b]{0.24\textwidth}\centering
\begin{tikzpicture}[scale=1.0,v/.style={circle,fill,inner sep=1.4pt}]
\node[v] (p) at (0.300,1.000) {};
\node[v] (q) at (1.300,1.000) {};
\node[v] (x) at (-0.200,0.000) {};
\node[v] (y) at (0.800,0.000) {};
\node[v] (w) at (1.800,0.000) {};
\node[v] (s1) at (-0.700,-0.600) {};
\node[v] (s2) at (0.300,-0.600) {};
\draw (p)--(x) (p)--(y) (p)--(w) (q)--(x) (q)--(y) (q)--(w) (x)--(s1) (x)--(s2);
\node[above] at (p) {\footnotesize$p$};
\node[above] at (q) {\footnotesize$q$};
\node[right] at (x) {\footnotesize$x$};
\end{tikzpicture}
\\[2pt]{\small $c=67$, $m=7$}
\end{minipage}\hfill
\begin{minipage}[b]{0.24\textwidth}\centering
\begin{tikzpicture}[scale=1.0,v/.style={circle,fill,inner sep=1.4pt}]
\node[v] (v) at (0.000,0.850) {};
\node[v] (a) at (-0.750,0.400) {};
\node[v] (b) at (0.750,0.400) {};
\node[v] (c) at (-0.750,-0.450) {};
\node[v] (d) at (0.000,-0.850) {};
\node[v] (e) at (0.750,-0.450) {};
\node[v] (pv) at (0.000,1.550) {};
\draw (v)--(c) (v)--(d) (v)--(e) (a)--(b) (a)--(c) (a)--(d) (a)--(e) (b)--(c) (b)--(d) (b)--(e) (c)--(d) (c)--(e) (d)--(e) (v)--(pv);
\node[left] at (v) {\footnotesize$v$};
\node[left] at (a) {\footnotesize$a$};
\node[right] at (b) {\footnotesize$b$};
\end{tikzpicture}
\\[2pt]{\small $c=90$, $m=7$}
\end{minipage}\hfill
\begin{minipage}[b]{0.24\textwidth}\centering
\begin{tikzpicture}[scale=1.0,v/.style={circle,fill,inner sep=1.4pt}]
\node[v] (o) at (0.000,0.000) {};
\node[v] (l1) at (0.000,0.700) {};
\node[v] (m1) at (-0.600,-0.350) {};
\node[v] (m2) at (-1.200,-0.700) {};
\node[v] (n1) at (0.600,-0.350) {};
\node[v] (n2) at (1.200,-0.700) {};
\draw (o)--(l1) (o)--(m1) (m1)--(m2) (o)--(n1) (n1)--(n2);
\end{tikzpicture}
\\[2pt]{\small $c=25$, $m=6$}
\end{minipage}
\caption{The seven sporadic graphs of Table~\ref{tab:sporadic}, with their values of $c$ and their numbers $m$ of vertices. In the graph with $c=57$, the hexagon is drawn without four of its sides; these form the two removed paths with three vertices each.}
\label{fig:sporadic}
\end{figure}

\begin{proof}
The values $19$, $25$, $32$ and $57$ follow from Example~\ref{ex:formulas}; for $57$, $\Phi$ consists of two copies of $K_{1,2}$.

For $c=35$: a connected set is either one of the two pendant vertices, or a connected set $Q$ of $K_4-ab$ together with any of the pendant vertices attached at $Q$. The connected sets of $K_4-ab$ are all nonempty subsets of its vertex set other than $\{a,b\}$, hence $14$ sets. Summing $2^{|Q\cap\{a,z\}|}$ over all nonempty $Q$ gives $3\cdot3\cdot2\cdot2-1=35$; removing $Q=\{a,b\}$ subtracts $2$, and the pendant vertices add $2$, giving $35$.

For $c=67$: glue $K_{2,3}$ and the star $K_{1,2}$ at $x$ (Lemma~\ref{lem:rules}(c)). Let $\{p,q\}$ be the smaller side and $\{x,y,z\}$ the larger one. The connected sets of $K_{2,3}$ containing $x$ are $\{x\}$ and the sets $\{x\}\cup S\cup S'$ with $\emptyset\ne S\subseteq\{p,q\}$ and $S'\subseteq\{y,z\}$; there are $1+3\cdot4=13$. Also $K_{2,3}-x=C_4$ has $c=13$, and the star contributes $c_x=4$ and $c(K_{1,2}-x)=2$.

For $c=90$: let $H=K_6-va-vb$ and glue $H$ with an edge at $v$. In $H$, the sets containing $v$ that are disconnected are $\{v,a\}$, $\{v,b\}$ and $\{v,a,b\}$, so $c_v(H)=32-3=29$; and $H-v=K_5$ has $c=31$. The edge contributes $c_v=2$ and $1$.
\end{proof}

\subsection{The base}

\begin{lemma}\label{lem:base}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Lam_3\supseteq\{3,4,6,7\}$, $\Lam_4\supseteq[4,8]\cup[10,15]$, $\Lam_5\supseteq[5,24]\cup[26,31]$, $\Lam_6\supseteq[6,25]\cup[27,63]$ and $\Lam_7\supseteq[7,127]$.
\item $V_5\supseteq[17,24]\cup[26,31]$, $V_6\supseteq[32,63]$ and $V_7\supseteq[64,127]$.
\end{enumerate}
\end{lemma}

\begin{proof}
We apply the rules of Lemma~\ref{lem:threerules}, starting from $V_1=\Lam_1=\{1\}$ and $\Lam_0=\{0\}$, one order at a time. At each order we use only the inclusions already established at smaller orders, and we record only inclusions. We give the order $m=5$ in full; Table~\ref{tab:base} lists every order.

For $m=5$, the rule (C) applied to $\Lam_4\supseteq[4,8]\cup[10,15]$ gives $16+([4,8]\cup[10,15])=[20,24]\cup[26,31]$. The rule (N) with $(d,r)=(1,2)$ gives $2^4-2^2+2^1+1+\Lam_2\supseteq15+\{2,3\}=\{17,18\}$. The sporadic graph with $c=19$ (Lemma~\ref{lem:sporadic}) supplies the remaining value, so $V_5\supseteq[17,24]\cup[26,31]$. By (U), $\Lam_4+1\supseteq[5,9]\cup[11,16]$ and $7+3=10\in V_3+\Lam_2$. Together with $V_5$, this gives $\Lam_5\supseteq[5,24]\cup[26,31]$.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{tabular}{c P{3.0cm} P{3.7cm} c P{1.7cm} P{3.4cm}}
\toprule
$m$ & cones (C) & near-cones (N), with $(d,r)$ & sporadic & $V_m\supseteq$ & $\Lam_m\supseteq$ by (U) and $V_m$\\
\midrule
2 & $2+\{1\}=\{3\}$ & --- & --- & $\{3\}$ & $\{1\}+1$; so $\{2,3\}$\\
3 & $4+\{2,3\}=\{6,7\}$ & --- & --- & $\{6,7\}$ & $\{2,3\}+1$; so $\{3,4,6,7\}$\\
4 & $8+\{3,4,6,7\}=\{11,12,14,15\}$ & $(1,1)$: $10$; $(2,0)$: $13$ & --- & $[10,15]$ & $\{3,4,6,7\}+1$, $3+3$; so $[4,8]\cup[10,15]$\\
5 & $16+\Lam_4$: $[20,24]\cup[26,31]$ & $(1,2)$: $15+\{2,3\}=\{17,18\}$ & $19$ & $[17,24]\cup[26,31]$ & $[5,9]\cup[11,16]$, $7+3$; so $[5,24]\cup[26,31]$\\
6 & $32+\Lam_5$: $[37,56]\cup[58,63]$ & $(1,3)$: $27+\{3,4,6,7\}=\{30,31,33,34\}$; $(2,2)$: $34+\{2,3\}=\{36,37\}$ & $32,35,57$ & $[32,63]$ & $[6,25]\cup[27,32]$; so $[6,25]\cup[27,63]$\\
7 & $64+\Lam_6$: $[70,89]\cup[91,127]$ & $(1,4)$: $51+[13,15]=[64,66]$; $(2,3)$: $62+\{6,7\}=\{68,69\}$ & $67,90$ & $[64,127]$ & $[7,26]\cup[28,64]$, $24+3$; so $[7,127]$\\
\bottomrule
\end{tabular}
\caption{The steps of the proof of Lemma~\ref{lem:base}. In the cone and near-cone columns, $\Lam_r$ stands for the part of $\Lam_r$ established in the previous rows. The column (U) lists $\Lam_{m-1}+1$ and the sums $x+y$ with $x\in V_a$, $y\in\Lam_{m-a}$ that are needed; for instance $3+3\in V_2+\Lam_2$ and $24+3\in V_5+\Lam_2$.}
\label{tab:base}
\end{table}

\begin{remark}\label{rem:sharpbase}
Two statements must be distinguished here: a value may fail to be produced by the rules (C) and (N), and a value may fail to be realized by any graph. Lemma~\ref{lem:base} is sharp in the second sense: $5\notin\Lam_3$, $9\notin\Lam_4$, $25\notin\Lam_5$, $26\notin\Lam_6$ and $16,25\notin V_5$, by the computation of Section~\ref{sec:computation}. In the first sense, even with every sporadic graph of smaller order available, the rules (C) and (N) produce on five vertices every value in $[17,31]$ except $19$ and $25$, on six vertices every value in $[32,63]$ except $32$, $35$ and $57$, and on seven vertices every value in $[64,127]$ except $67$ and $90$ (Section~\ref{sec:computation}). All these values except $25$ do lie in $V_m$, and the six sporadic graphs above the line in Table~\ref{tab:sporadic} realize them. The remaining sporadic graph realizes $25$ on six vertices.
\end{remark}

\subsection{The induction}

\begin{theorem}\label{thm:dyadic}
For every $m\ge8$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item[$(\mathrm G_m)$] $V_m\supseteq[2^{m-1},2^m-1]$;
\item[$(\mathrm H_m)$] $\Lam_m\supseteq[m,2^m-1]$.
\end{enumerate}
Together with Lemma~\ref{lem:base}, $(\mathrm G_m)$ holds for all $m\ge6$ and $(\mathrm H_m)$ for all $m\ge7$.
\end{theorem}

The two assertions play different roles. The assertion $(\mathrm H_m)$ provides auxiliary graphs, possibly disconnected, with every count from $m$ to $2^m-1$; the assertion $(\mathrm G_m)$ provides connected graphs for the upper half of the range. We prove $(\mathrm G_m)$ from earlier $(\mathrm H)$-statements, and then obtain $(\mathrm H_m)$ by combining $(\mathrm G_m)$ with the isolated-vertex rule (U). In the proof of $(\mathrm G_m)$ the interval splits as
\[
[2^{m-1},2^m-1]=\underbrace{[2^{m-1},\,2^{m-1}+m-2]}_{\text{near-cones}}\ \cup\ \underbrace{[2^{m-1}+m-1,\,2^m-1]}_{\text{cones}}.
\]

\begin{proof}
We use induction on $m\ge8$. Assume $(\mathrm H_{m'})$ for $7\le m'<m$; for $m'=7$ this is Lemma~\ref{lem:base}.

\emph{Proof of $(\mathrm G_m)$.} By (C) and $(\mathrm H_{m-1})$, $V_m\supseteq2^{m-1}+[m-1,2^{m-1}-1]=[2^{m-1}+m-1,2^m-1]$. It remains to realize $2^{m-1}+j$ for $0\le j\le m-2$. By (N), it suffices to find $d\ge1$ and $r\ge0$ with $d+r+2=m$ and
\begin{equation}\label{eq:need}
x_j:=2^r-2^d-d+j\in\Lam_r.
\end{equation}
The parameters must satisfy two constraints. For the largest $j=m-2$ we need $x_j\le2^r-1$, which holds exactly when $2^d+d\ge m-1$. For the smallest $j=0$ we need $x_j\ge r$, which requires $2^d$ to be small compared with $2^r$. For $m\ge12$ we take the least $d$ with $2^d+d\ge m-1$: this meets the first constraint and keeps $d$ close to $\log_2m$, so that $r=m-2-d$ is large. For $8\le m\le11$ this choice leaves $r$ too small, and we use Lemma~\ref{lem:base}(a) instead:
\begin{itemize}
\item $m=8$: $(d,r)=(2,4)$, $x_j=10+j\in[10,15]$ for $j\le5$; $(3,3)$, $x_6=3$.
\item $m=9$: $(2,5)$, $x_j=26+j\in[26,31]$ for $j\le5$; $(3,4)$, $x_6=11$ and $x_7=12$.
\item $m=10$: $(3,5)$, $x_j=21+j\in[21,29]\setminus\{25\}$ for $j\ne4$; $(2,6)$, $x_4=62$.
\item $m=11$: $(3,6)$, $x_j=53+j\in[53,62]$.
\end{itemize}
Now let $m\ge12$, let $d$ be the least integer $d\ge1$ with $2^d+d\ge m-1$, and put $r=m-2-d$. Then $d\ge3$. If $d=3$, then $m=12$ and $r=7$. If $d\ge4$, minimality of $d$ gives $2^{d-1}+d-1<m-1$, so $r=m-2-d\ge2^{d-1}-1\ge7$ and $r\ge d+1$. In both cases $r\ge7$ and $r\ge d+1$. Then
\[
x_j\le2^r-2^d-d+m-2\le2^r-1,
\]
because $m-1\le2^d+d$. Also
\[
x_j\ge2^r-2^d-d\ge2^r-2^{r-1}-(r-1)=2^{r-1}-r+1\ge r,
\]
because $r\ge d+1\ge4$. So $x_j\in[r,2^r-1]\subseteq\Lam_r$ by $(\mathrm H_r)$, which holds since $7\le r<m$.

\emph{Proof of $(\mathrm H_m)$.} By (U) and $(\mathrm H_{m-1})$, $\Lam_m\supseteq[m-1,2^{m-1}-1]+1=[m,2^{m-1}]$. By $(\mathrm G_m)$, $\Lam_m\supseteq V_m\supseteq[2^{m-1},2^m-1]$.
\end{proof}

\begin{example}\label{ex:128}
Take $k=128=2^7$. Then $m=8$ and $j=0$, and the proof uses $(d,r)=(2,4)$, with $x_0=2^4-2^2-2=10=c(P_4)$. So the near-cone $N(2,P_4)$, formed by the path $P_4$ and the vertices $u$, $\ell_1$, $\ell_2$, $w$, is a connected graph with $8$ vertices and
\[
c(N(2,P_4))=2^7-2^4+2^2+2+10=128.
\]
Seven vertices are not enough, since then $c\le2^7-1$.
\end{example}

\begin{corollary}\label{cor:all17}
Every integer $k\ge17$ equals $c(G)$ for some connected graph $G$. If $k\ge32$, or $17\le k\le31$ and $k\ne25$, then $G$ can be chosen with $\lfloor\log_2k\rfloor+1$ vertices, the least possible number. The value $25$ needs six vertices.
\end{corollary}

\begin{proof}
Let $m=\lfloor\log_2k\rfloor+1$, so $2^{m-1}\le k\le2^m-1$. If $m\ge6$, then $k\in V_m$ by Theorem~\ref{thm:dyadic}. If $m=5$ and $k\ne25$, then $k\in V_5$ by Lemma~\ref{lem:base}. The spider of Table~\ref{tab:sporadic} gives $25\in V_6$, and $25\notin V_5$ by Table~\ref{tab:n5}. Fewer than $m$ vertices are impossible, because $c\le2^{m-1}-1<k$ on $m-1$ vertices.
\end{proof}

\begin{remark}[An algorithm]\label{rem:algorithm}
The proofs are constructive. For $m\ge7$ and $v\in[m,2^m-1]$, the following recursive procedure returns a graph $\mathrm{Re}(m,v)$ with $m$ vertices and $c=v$, which is connected when $v\ge2^{m-1}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $m=7$, return the graph given by the proof of Lemma~\ref{lem:base}.
\item If $v<2^{m-1}$, return $\mathrm{Re}(m-1,v-1)$ together with an isolated vertex.
\item If $v\ge2^{m-1}+m-1$, return the cone over $\mathrm{Re}(m-1,v-2^{m-1})$.
\item Otherwise put $j=v-2^{m-1}$, choose $(d,r)$ as in the proof of Theorem~\ref{thm:dyadic}, and return $N(d,R)$. Here $R=\mathrm{Re}(r,x_j)$ if $r\ge7$, and $R$ is the graph given by the proof of Lemma~\ref{lem:base} if $r\le6$.
\end{enumerate}
Each step makes at most one recursive call, on fewer vertices. Apart from that call, it uses $O(m)$ operations on integers with at most $m$ bits and writes $O(m^2)$ edges. Hence $\mathrm{Re}(m,v)$ is computed in time polynomial in $m$. For $k\ge64$, the graph $\mathrm{Re}(m,k)$ with $m=\lfloor\log_2k\rfloor+1\ge7$ is connected, has the least possible number of vertices, and is found in time polynomial in $\log k$. For $32\le k\le63$ the procedure does not apply, since $m=6$; a connected graph with six vertices and $c=k$ is given by the proof of Lemma~\ref{lem:base}(b). The procedure cannot simply be extended to $m=6$, because $26\notin\Lam_6$. For example, $c=10^{100}$ is realized on $333$ vertices. Section~\ref{sec:computation} reports a check of this procedure.
\end{remark}

\section{Proofs of the main results}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
(1)$\Leftrightarrow$(2) is Theorem~\ref{thm:reduction}. (2)$\Rightarrow$(3) is Corollary~\ref{cor:upto16}, which excludes exactly $2,4,5,8,9,16$ below $17$. (3)$\Rightarrow$(2): for $k\le15$ use Lemma~\ref{lem:upto4}, and for $k\ge17$ use Corollary~\ref{cor:all17}.

For the last assertions, let $k\ge32$ and let $G$ be the graph of Corollary~\ref{cor:all17}, with $m=\lfloor\log_2k\rfloor+1$ vertices. Then $X_G$ is a union of $m$ Knaster continua, any two meeting in at most one point (Lemma~\ref{lem:XG}(c)), and $|\D(X_G)|=k$ by Proposition~\ref{prop:realization}. Conversely, if $|\D(X)|=k$ and $\D(X)$ has $n$ minimal elements, then $k=c(\Gamma)\le2^n-1$ by Proposition~\ref{prop:necessity} and Lemma~\ref{lem:rules}(f). Hence $n\ge m$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:B}]
(a) is the case $k\ge256$ of Theorem~\ref{thm:A}. For (b), a finite metric space is discrete, so two finite metric spaces are homeomorphic exactly when they have the same cardinality; also $\D(X)\ne\emptyset$. Apply Theorem~\ref{thm:A}. For (c), $2^m\in\{2,4,8,16\}$ for $1\le m\le4$, while $2^0=1$ and $2^m\ge32$ for $m\ge5$ are allowed values.
\end{proof}

\section{Computational verification}\label{sec:computation}

The proofs above do not use a computer. We checked every explicit finite graph count and certificate in this paper, and the computer-assisted results of \cite{CORa}, with programs written for this purpose. No program uses SageMath or nauty.

\emph{Counting.} We compute $c(G)$ in three ways.
\begin{enumerate}[label=\textup{(\roman*)}]
\item By testing all $2^n-1$ nonempty vertex sets.
\item By the ESU enumeration scheme \cite{We}, which lists each connected set once, in Python and in C.
\item By a recurrence. For a nonempty vertex set $S$ let $g(S)=1$ if $G[S]$ is connected and $g(S)=0$ otherwise. The component of $G[S]$ containing $\min S$ is the only set $T\subseteq S$ with $\min S\in T$, $G[T]$ connected, and no edge between $T$ and $S\setminus T$. So the sum of $g(T)$ over all sets $T\subseteq S$ with $\min S\in T$ and no edge between $T$ and $S\setminus T$ equals $1$. Hence $g(S)=1-\sum g(T)$, the sum running over such sets $T\ne S$.
\end{enumerate}

\emph{Generation of graphs on at most eight vertices.} Program A takes the graphs on at most seven vertices from the atlas of Read and Wilson \cite{RW}, as distributed with NetworkX \cite{NX}. Deleting a vertex from a graph on eight vertices leaves a graph on seven vertices, which need not be connected. So A extends each of the $1044$ graphs on seven vertices, connected or not, by every nonempty neighbourhood of a new vertex. It removes isomorphic copies in two independent ways: by Weisfeiler--Lehman hashing followed by an exact isomorphism test, and by comparing canonical graph6 strings (Appendix~\ref{app:witnesses}). Both give the $11117$ connected graphs on eight vertices of OEIS A001349 \cite{OEIS}. Program B, written in C, uses no atlas and no isomorphism test. It runs over all labeled graphs on at most seven vertices, and over the graphs on eight vertices obtained by extending the labeled graphs on seven vertices with nonincreasing degree sequence; every graph has such a labeling. Its numbers of labeled connected graphs agree with OEIS A001187.

\emph{Results for small orders.} Program A counts with methods (i) and (ii), program B with (iii), and they give the same set $V_n$ for every $n\le8$. Every value in $[1,255]$ except $2,4,5,8,9,16$ occurs, and every value in $[17,127]$ occurs on at most seven vertices. This confirms \cite[Remark~3.20]{CORa}; we found no discrepancy.\footnote{The program in \cite[Remark~3.20]{CORa} contains a de-duplication loop that compares the methods \texttt{vertex\_iterator} without calling them, so it removes nothing. The result is unaffected, because \texttt{connected\_subgraph\_iterator} lists each connected induced subgraph once by default.} For each $n\le8$, $V_n$ contains every integer in $[\Tr{n},2^n-1]$ except $16,25$ $(n=5)$; $22,23,26$ $(n=6)$; $29,30,31,35$ $(n=7)$; and $37,38,39,40,43,50,55$ $(n=8)$. Program A selects the witnesses of Appendix~\ref{app:witnesses}; program B rederives each witness on at most seven vertices by brute force over all labeled graphs, and confirms the least edge counts on eight vertices.

\emph{The construction of Section~\ref{sec:large}.} We implemented Lemma~\ref{lem:base} and the procedure of Remark~\ref{rem:algorithm} literally, and checked the gaps stated in Remark~\ref{rem:sharpbase}. An independently written checking program re-checked each of the $353$ derivations for $m\le7$. For every $k\in[17,70000]$, and for $300$ random $k<2^{22}$, we built the resulting graph and counted its connected sets with the C version of method (ii). For every $8\le m\le16$ and every $v\in[m,2^m-1]$, the graph $\mathrm{Re}(m,v)$ has exactly $m$ vertices, is connected when $v\ge2^{m-1}$, and has $c=v$; in total $130708$ graphs were checked.

\emph{Subtrees.} We also re-verified the computer-assisted parts of \cite{CSW}: the list of $34$ exceptions, from all trees with at most $18$ vertices, generated and counted in two independent ways; the caterpillar search; and the base case of \cite[Proposition~3]{CSW}. The details are in the supplementary material.

\emph{Formalization in Lean.} The supplementary material also contains a formalization in Lean~4 with Mathlib, in the directory \texttt{lean}. It proves that a positive integer is a value of $c$ on a finite connected graph if and only if it lies outside $\{2,4,5,8,9,16\}$, which is the equivalence of (2) and (3) in Theorem~A, together with Corollary~5.8, including the exception~$25$. The proof follows Sections~2, 4 and~5: the rules (U), (C) and (N), the sporadic graphs, the $353$ derivations of Lemma~5.4, and Theorem~5.6. The values $16$ and $25$ on five vertices are excluded by a kernel computation over all $2^{10}$ labeled graphs on five vertices, using a counting procedure proved equal to $c$.

The topological part is formalized as well. For pieces with the properties of Lemma~3.5, the formalization proves Lemmas~3.1, 3.6 and~3.7, Proposition~3.8 and the counting argument of Proposition~3.2, including the inclusion of~(3.1) that we supplied. It proves Proposition~3.15 and Theorem~3.16 of \cite{CORa} for spaces with finite $\D(X)$, along the lines of their proofs. Finiteness gives the maximal elements directly, and the formal proof uses only that $\D(X)$ is finite and that $X$ is connected. The Knaster continuum is constructed as the inverse limit of the tent map $t\mapsto1-|2t-1|$ on $[0,1]$, a standard model of the bucket handle. The formalization proves that it is an infinite indecomposable metrizable continuum without isolated points. Construction~3.4 is realized without a quotient, as a subspace of $Q\times\mathbb R^k$. The copy indexed by $i$ is the graph of $x\mapsto g_i(x)e_i$, where $e_i$ is the $i$th unit vector and $g_i$ is a continuous function on $Q$ vanishing exactly at the attachment points of that copy. Two copies then meet exactly at their common attachment points. This space is homeomorphic to $X_G$ for a particular choice of attachment points, since the induced map from $X_G$ is a continuous bijection from a compact space onto a Hausdorff space. The formal proof does not use this: it proves Lemma~3.5 for this space directly.

Theorem~A, including the least number of pieces, and Corollary~B(a) and~(c) are thus proved with no hypotheses. Not formalized are Corollary~B(b), which concerns the topology of $\D(X)$, and the computations of this section. The formalization uses neither \texttt{sorry} nor \texttt{native\_decide}, and its results depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It was replayed through the kernel with \texttt{leanchecker} and checked by the independent type checker \texttt{nanoda}.

\emph{Supplementary material.} The programs, their outputs and the Lean formalization form the supplementary material of this paper, version~2.3. It is available, together with the companion note \cite{Ill} and the first prompt given to Claude, at \url{https://github.com/LucasAlves8Sp/ALL-FINITE-CARDINALITIES-OF-THE-HYPERSPACE-OF-REGULAR-SUBCONTINUA}. One script reruns all computations in about five minutes and reproduces every output file exactly. The file \texttt{CHECKS.md} maps each computational statement of this paper to the program that checks it and to its output, and explains how each generator is complete and how it removes duplicates. The file \texttt{MANIFEST.txt} lists SHA-256 checksums of all files.

\section*{AI disclosure}

Claude Opus 5.5 (Anthropic) was used extensively as a generative research and writing tool, and most of the work was done by it. In an iterative process directed by the author, the model carried out most of the exploratory proof development, found the near-cones of Section~\ref{sec:large}, wrote and ran the programs of Section~\ref{sec:computation}, and generated most of the first draft of the manuscript and the accompanying Lean~4 formalization. The author formulated the problem and the objectives, namely Questions~3.5 and~3.21 of \cite{CORa}, provided the mathematical context and constraints, and steered the iterations through prompts and feedback. The author also supplied ideas and suggested strategies: the reduction to graphs through \cite[Theorem~3.16]{CORa}, the realization by Knaster continua glued at points, the exclusion of $16$, and the theorem of \cite{CSW} on subtrees as a fallback. The author selected and revised the outputs and reviewed the final arguments.

The manuscript then went through many rounds of writing, revision and checking. In each round the author, with ChatGPT-Astra (OpenAI), reviewed the paper, the proofs and the supplementary material and sent feedback, and Claude revised the text, the programs and the formalization; AI was used again for proofreading and review. The explicit finite graph counts are checked by the programs of the supplementary material, and Theorem~A is formally verified in Lean. No independent expert has yet verified the proofs. The author takes full responsibility for the content.

\appendix

\section{Witnesses for the values from 17 to 127}\label{app:witnesses}

A \emph{witness} for an integer $k$ is a connected graph $G$ with $c(G)=k$. We record witnesses as graph6 strings. A \emph{graph6 string} is a standard printable encoding of a finite labeled graph with vertex set $\{0,\dots,n-1\}$: its first character encodes $n$, and the remaining characters encode the entries above the diagonal of the adjacency matrix, read column by column, six bits per character.

\emph{Canonical strings.} A graph6 string depends on the labeling. For a fixed $n$ all graph6 strings have the same length, and we compare them lexicographically by their ASCII characters. The \emph{canonical graph6 string} of a graph is the least graph6 string among all its labelings with vertex set $\{0,\dots,n-1\}$; two graphs are isomorphic if and only if their canonical strings coincide. A labeling attaining the canonical string need not be unique, since automorphisms can give several, but the labeled graph on $\{0,\dots,n-1\}$ that it produces is unique; we call it the \emph{canonical labeled graph}. Table~\ref{tab:n5} and this appendix use canonical labeled graphs.

\emph{Witness rule.} For each $k\in[17,127]$ the table gives a witness: a connected graph $G$ with $c(G)=k$ of least possible order $n$; among those, of least edge count; and among those, the one with the least canonical graph6 string. Equivalently, if $n$ is the least order of a connected graph with $c=k$, the witness is the labeled graph on $\{0,\dots,n-1\}$ with $c=k$ and least edge count whose graph6 string is least. The table lists $k$, $n$ and the canonical string. Program~B of Section~\ref{sec:computation} rederives every entry by brute force over all labeled graphs on at most seven vertices. Edge lists are in the supplementary file \texttt{witnesses\_small.csv}.

{\footnotesize
\begin{longtable}{rcl@{\hspace{3em}}rcl@{\hspace{3em}}rcl}
\toprule
$k$ & $n$ & graph6 & $k$ & $n$ & graph6 & $k$ & $n$ & graph6 \\
\midrule
\endfirsthead
\toprule
$k$ & $n$ & graph6 & $k$ & $n$ & graph6 & $k$ & $n$ & graph6 \\
\midrule
\endhead
\bottomrule
\endfoot
17 & 5 & \verb!D@s! & 54 & 6 & \verb!EB~o! & 91 & 7 & \verb!F?Nv_! \\
18 & 5 & \verb!DJc! & 55 & 6 & \verb!EFz_! & 92 & 7 & \verb!F?Fno! \\
19 & 5 & \verb!DBk! & 56 & 6 & \verb!EFzg! & 93 & 7 & \verb!F@Q~o! \\
20 & 5 & \verb!D?{! & 57 & 6 & \verb!EL~o! & 94 & 7 & \verb!F?Fnw! \\
21 & 5 & \verb!D@{! & 58 & 6 & \verb!EFzw! & 95 & 7 & \verb!F?]~_! \\
22 & 5 & \verb!DJk! & 59 & 6 & \verb!EF~w! & 96 & 7 & \verb!F@Vn_! \\
23 & 5 & \verb!DB{! & 60 & 6 & \verb!E]~o! & 97 & 7 & \verb!F@N^W! \\
24 & 5 & \verb!DLs! & 61 & 6 & \verb!E]~w! & 98 & 7 & \verb!F?Nvo! \\
25 & 6 & \verb!E@QW! & 62 & 6 & \verb!E^~w! & 99 & 7 & \verb!F@vf_! \\
26 & 5 & \verb!DFw! & 63 & 6 & \verb!E~~w! & 100 & 7 & \verb!F?B~o! \\
27 & 5 & \verb!DF{! & 64 & 7 & \verb!F?DnO! & 101 & 7 & \verb!F?B~w! \\
28 & 5 & \verb!DN{! & 65 & 7 & \verb!F??^o! & 102 & 7 & \verb!F?F~w! \\
29 & 5 & \verb!D]{! & 66 & 7 & \verb!F?C^W! & 103 & 7 & \verb!F?N~o! \\
30 & 5 & \verb!D^{! & 67 & 7 & \verb!F?KuW! & 104 & 7 & \verb!F?^vo! \\
31 & 5 & \verb!D~{! & 68 & 7 & \verb!F?Cng! & 105 & 7 & \verb!F@^vo! \\
32 & 6 & \verb!E?NW! & 69 & 7 & \verb!F?@|w! & 106 & 7 & \verb!F@vv_! \\
33 & 6 & \verb!E@Ug! & 70 & 7 & \verb!F??Fw! & 107 & 7 & \verb!F?^~o! \\
34 & 6 & \verb!EJ]G! & 71 & 7 & \verb!F??Nw! & 108 & 7 & \verb!FBnnO! \\
35 & 6 & \verb!E@Uw! & 72 & 7 & \verb!F?Cfw! & 109 & 7 & \verb!F@vvo! \\
36 & 6 & \verb!E?No! & 73 & 7 & \verb!F??^w! & 110 & 7 & \verb!FBzv_! \\
37 & 6 & \verb!E?Bw! & 74 & 7 & \verb!F?C^w! & 111 & 7 & \verb!F@vvw! \\
38 & 6 & \verb!E?Fw! & 75 & 7 & \verb!F@Q^G! & 112 & 7 & \verb!F?~v_! \\
39 & 6 & \verb!E@Rw! & 76 & 7 & \verb!F?Cnw! & 113 & 7 & \verb!F?~vg! \\
40 & 6 & \verb!E?Nw! & 77 & 7 & \verb!F??~w! & 114 & 7 & \verb!F@~vg! \\
41 & 6 & \verb!E@Nw! & 78 & 7 & \verb!F?Dno! & 115 & 7 & \verb!F?~vw! \\
42 & 6 & \verb!E?^o! & 79 & 7 & \verb!F@Um_! & 116 & 7 & \verb!F?~~w! \\
43 & 6 & \verb!E@Vw! & 80 & 7 & \verb!F?LVw! & 117 & 7 & \verb!F@~~w! \\
44 & 6 & \verb!E?^w! & 81 & 7 & \verb!F@Q^W! & 118 & 7 & \verb!FFzng! \\
45 & 6 & \verb!E@vg! & 82 & 7 & \verb!F?Dnw! & 119 & 7 & \verb!FFzfw! \\
46 & 6 & \verb!EBn_! & 83 & 7 & \verb!F?@~o! & 120 & 7 & \verb!FFznw! \\
47 & 6 & \verb!E@vo! & 84 & 7 & \verb!F?D~o! & 121 & 7 & \verb!FFz~o! \\
48 & 6 & \verb!EBz_! & 85 & 7 & \verb!F?@~w! & 122 & 7 & \verb!FFz~w! \\
49 & 6 & \verb!E@vw! & 86 & 7 & \verb!F?Fng! & 123 & 7 & \verb!FF~~w! \\
50 & 6 & \verb!EJfw! & 87 & 7 & \verb!F@Umg! & 124 & 7 & \verb!F]~vw! \\
51 & 6 & \verb!E?~o! & 88 & 7 & \verb!F?NNg! & 125 & 7 & \verb!F]~~w! \\
52 & 6 & \verb!E?~w! & 89 & 7 & \verb!F?N^_! & 126 & 7 & \verb!F^~~w! \\
53 & 6 & \verb!E@~w! & 90 & 7 & \verb!F@]v_! & 127 & 7 & \verb!F~~~w! \\
\end{longtable}
}

\end{document}